\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Exact divisor counts and column energy on products of three primes},
 pdfsubject={Analytic number theory and Goldbach-type problems},
 pdfauthor={Jihang Chen, Changlong Du, Yu Peng},
 pdfkeywords={divisor counts, reflected primes, exponential sums, column energy, Goldbach problem}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\ifXeTeX
  
\fi

\title[Divisor counts and column energy]{Exact divisor counts and column energy\\
on products of three primes}
\author{Jihang Chen}
\author{Changlong Du}
\author{Yu Peng}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\begin{abstract}
For an even integer $N$, give unit weight to the integers $x$ in the
middle third of $[0,N]$ for which $(x,N)=1$ and $N-x$ is prime.
We study how much the divisor counts up to $N^{3/4}$ determine about
the distribution of a logarithmic price across large prime factors.
Outside $O_A(X/(\log X)^A)$ even integers in $(X,2X]$, a perturbation
with weights in $\{0,1,2\}$ preserves every such count exactly.
It acts only on products of three distinct primes. Its signed price
change tends to zero, while its weighted squared column displacement
stays bounded below. The analytic step supplies two cofactor shapes
at the same centre and prime column. A large fibre of a map on sign
vectors then enforces all the integer equalities simultaneously.
\end{abstract}
\maketitle
\markboth{J. Chen, C. Du, and Y. Peng}{Divisor counts and column energy}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{The observable and the theorem}

Write $\mathbb P$ for the primes. For even $N$ let
\[
 \mathcal R_N=\{x\in\mathbb Z:N/3<x<2N/3,\ (x,N)=1,\ N-x\in\mathbb P\},
 \qquad P_N=|\mathcal R_N|.
\]
Our normalization is the ordered Goldbach singular series
\[
 \sigma(N)=2\prod_{\ell>2}\left(1-\frac{1}{(\ell-1)^2}\right)
           \prod_{\substack{\ell\mid N\\\ell>2}}\frac{\ell-1}{\ell-2},
\]
where both products run over primes. In particular $\sigma(N)\gg 1$.
We have $P_N\sim N/(3\log N)$ by the prime number theorem. Indeed,
for $p=N-x$ in the middle third, $p\mid N$ can only occur at $p=N/2$.

The table is a function $w:\mathcal R_N\to\{0,1,2\}$ with baseline
$\mathbf 1$. For each prime $N^{0.71}<r<N^{0.72}$ set
\[
 \mathcal C_r=\{(u,v)\in\mathbb P^2:N^{0.07}<u<N^{0.13},\
                  u<v,\ ruv\in\mathcal R_N\}.
\]
The large prime $r$ is unique and the order of $u,v$ removes multiplicity.
With natural logarithms throughout, set
\begin{align*}
 f(r,uv)&=\frac{\log r\,\log u\,\log v}{(\log(ruv))^2},\\
 F_r(w)&=\frac{1}{\sigma(N)P_N}\sum_{(u,v)\in\mathcal C_r}w(ruv)f(r,uv),
 & D_r(w)&=F_r(w)-F_r(\mathbf 1).
\end{align*}
The denominator and the column set are fixed before any weight changes.
The question in \cite{Question} asks for a sequence of such tables.
The existence construction in \cite{Existence} and its extension
\cite{Typical} lead to the following stronger formulation.

\begin{theorem}\label{thm:sep}
Fix $0.71<a<b<0.72$ and $A>0$. For all sufficiently large $X$, all but
$O_{a,b,A}(X/(\log X)^A)$ even $N$ in $(X,2X]$ admit a table $w$
which differs from $\mathbf 1$ only on rows in $\mathcal C_r$ with
$N^a<r<N^b$. For this same table,
\begin{equation}\label{eq:exact}
 \sum_{\substack{x\in\mathcal R_N\\d\mid x}}\bigl(w(x)-1\bigr)=0
       \qquad (1\le d\le N^{3/4},\ d\in\mathbb Z)
\end{equation}
and
\begin{equation}\label{eq:energy}
 \left|\sum_r D_r(w)\right|\ll_{a,b}\frac{1}{\log X},
 \qquad
 \sum_r |D_r(w)|\gg_{a,b}1,
 \qquad
 \sum_r rD_r(w)^2\gg_{a,b}1 .
\end{equation}
\end{theorem}

The first bound is for a signed sum. It is compatible with the second
because the sign can change across columns. The comparison in
\cite{Comparison} allows a change in the reflected-prime indicator.
Here every row is drawn from the original $\mathcal R_N$ and only its
multiplicity can change. Prime rows retain unit weight.

\section{Scales and analytic inputs}

It suffices to work on $X<N\le 1.1X$. At the end we apply this local
argument at $X,1.1X,\ldots$ a bounded number of times and intersect
the last block with the required interval. Write $L=\log X$,
$e(t)=\exp(2\pi i t)$ and $\|t\|=\operatorname{dist}(t,\mathbb Z)$.
Choose $a<a'<b'<b$ and take
\[
 R=X^{a'}1.02^j\le X^{b'}\quad(j=0,1,\ldots),\qquad M=X/R.
\]
There are $\asymp_{a,b} L$ disjoint prime intervals
$\mathcal I_R=\mathbb P\cap(R,1.01R]$, choosing $a',b'$ at the
trisection points. In each box let $\mathcal M_i$ consist of $m=uv$
with $u,v$ prime, $0.55M<m\le0.56M$ and
\[
 X^{0.075}<u\le X^{0.080}\quad(i=1),\qquad
 X^{0.120}<u\le X^{0.125}\quad(i=2).
\]
Here $v\gg X^{0.155}$, so $u<v<r$. For $r\in\mathcal I_R$,
\[
 0.55X<rm\le 0.5656X,\qquad 0.4344X<N-rm<0.55X.
\]
Thus $N-rm$ lies strictly inside the auxiliary window
$\mathcal P=\mathbb P\cap(0.4X,0.6X]$ whenever it is prime.
Then $N-rm>r$, so it is coprime to $rm$. The fixed buffers in the
exponents imply $N^a<r<N^b$ and $N^{0.07}<u<N^{0.13}$ uniformly.

\begin{lemma}[Prime estimates used below]\label{lem:inputs}
For fixed $B,D>0$, uniformly for $X^{0.14}\le y\le 2X$,
$q\le L^B$ and $(h,q)=1$,
\[
 \pi(y;q,h)=\frac{\operatorname{Li}(y)}{\varphi(q)}+O_{B,D}(yL^{-D}).
\]
For $Y\ge 2$, $(c,q)=1$, $1\le q\le Y$ and
$|\alpha-c/q|\le q^{-2}$,
\[
 \left|\sum_{n\le Y}\Lambda(n)e(n\alpha)\right|
 \ll (Yq^{-1/2}+Y^{4/5}+\sqrt{Yq})\log^4(2Y).
\]
\end{lemma}
\begin{proof}
The first estimate is the Siegel--Walfisz theorem in the prime-counting
form \cite{IK}. Since $\log y\asymp L$, one may increase its fixed
modulus exponent and logarithmic accuracy before applying it. The
second is Vaughan's prime exponential sum estimate \cite{Vaughan}.
Only $Y\asymp X$ is needed here. Constants from Siegel--Walfisz need
not be effective.
\end{proof}

For $i=1,2$ put
\[
 A_i(N,r)=\#\{m\in\mathcal M_i:N-rm\in\mathcal P\}.
\]
We first compare the shapes in each column and then obtain a total
lower bound for shape 1. Both steps are required at the same $N$.

\section{Comparison at rotated frequencies}

\begin{lemma}\label{lem:rotate}
Fix $F\ge 1$. There are weights $0<\lambda_j\le C$ on equal cells of
the $m$-interval such that, for
\[
 \Delta_{Nr}=A_1(N,r)-
       \sum_{\substack{m\in\mathcal M_2\\ N-rm\in\mathcal P}}\lambda_{j(m)},
\]
one has
\[
 \sum_{r\in\mathcal I_R}\sum_{N\in\mathbb Z}|\Delta_{Nr}|^2
       \ll_F XRM^2 L^{-F}.
\]
The upper bound $C$ can be fixed independently of $F$ once $X$ is
large enough in terms of $F$.
\end{lemma}
\begin{proof}
Set $H=L^{F+10}$ and $J=\lceil L^{3F+50}\rceil$.
Partition $(0.55M,0.56M]$ into $J$ half-open cells and write
$n_{ij}$ for the count of shape $i$ in cell $j$.
For fixed $u$ the $v$-interval has length $0.01M/(Ju)$ at scale $M/u$.
Subtract the prime estimates in Lemma~\ref{lem:inputs} at its endpoints,
taking the error exponent larger than $3F+55$.
Summing over the allowed $u$ gives
\[
 n_{ij}\asymp M/(JL),\qquad |\mathcal M_i|\asymp M/L,
\]
since each prime reciprocal sum over $u$ is bounded above and below by
positive constants. The same argument for $q\le H$ and $(h,q)=1$,
now counting $v\equiv h\bar u\bmod q$, gives
\[
 \#\{m\in\mathcal M_i\text{ in cell }j:m\equiv h\bmod q\}
   =\frac{n_{ij}}{\varphi(q)}+O_{F,D}(ML^{-D})
\]
for any fixed $D$. Both primes in $m$ exceed $H$. This application of
Siegel--Walfisz to $v$ remains necessary for the comparison.

Take $\lambda_j=n_{1j}/n_{2j}$ and put
$c_m=\mathbf 1_{\mathcal M_1}(m)-\lambda_{j(m)}\mathbf 1_{\mathcal M_2}(m)$
inside the interval and zero elsewhere. Define
\[
 C(\alpha)=\sum_m c_m e(m\alpha),\qquad S(\alpha)=\sum_{p\in\mathcal P}e(p\alpha).
\]
Parseval gives the left side in the lemma as
\[
 \int_0^1 |S(\alpha)|^2\sum_{r\in\mathcal I_R}|C(r\alpha)|^2\,d\alpha .
\]
If $\alpha=c/q+\beta$ with $q\le H$ and $|\beta|\le2H/X$, freezing
$e(rm\beta)$ in each cell costs $O(MH/J)$. For the remaining rational
phase the main terms cancel in each reduced class. The total error is
$O_{F,D}(JHML^{-D})$. With $D>6F+80$ this gives
$|C(r\alpha)|\ll_F ML^{-F}$ uniformly.

Off these arcs Dirichlet approximation with denominator bound
$\lfloor X/H\rfloor$ gives a reduced $c/q$ with
$H<q\le X/H$ and $|\alpha-c/q|\le q^{-2}$.
Enlarge the $r$-sum of nonnegative squares to all integers in the box.
Expanding by $h=m-m'$ yields
\begin{align*}
 \sum_r |C(r\alpha)|^2
 &\ll RM+M\sum_{1\le h\le M}\min(R,\|h\alpha\|^{-1})\\
 &\ll RM+M(M/q+1)(R+q\log(2q))\\
 &\ll_F RM^2L^{-F-8}.
\end{align*}
Indeed, in blocks of $\lfloor q/2\rfloor$ consecutive $h$ the points
$h\alpha$ have separation at least $1/(2q)$ modulo one.
Pay $R$ for the closest point and sum a harmonic series for the rest.
The last bound uses $RM=X$ and that $R,M$ are fixed positive powers
of $X$ up to the stated exponent ranges. Finally
$\int_0^1|S|^2\ll X/L$. This proves the assertion.
\end{proof}

By Cauchy--Schwarz the sum over $N$ of
$(\sum_{r\in\mathcal I_R}|\Delta_{Nr}|)^2$ is $\ll_F X^3L^{-F}$.
Hence outside $O_F(XL^{8-F})$ centres in this box,
\begin{equation}\label{eq:rot}
 \sum_{r\in\mathcal I_R}|\Delta_{Nr}|\le X/L^4.
\end{equation}
The cell ratios enter only the comparison. They will never be put in
the integer table.

\section{A prime convolution supplies the first shape}

\begin{lemma}\label{lem:supply}
Let $B>20$ be fixed and $Q=L^B$. For each box, apart from
$O_B(XL^{16-B}+XQ^{-1/2})$ even $N$ in $(X,1.1X]$, one has
\[
 \sum_{r\in\mathcal I_R} A_1(N,r)\gg \sigma(N)X/L^3 .
\]
The constant in the lower bound is uniform over the boxes.
\end{lemma}
\begin{proof}
Write $W(\alpha)=\sum_{m\in\mathcal M_1}\sum_{r\in\mathcal I_R}e(mr\alpha)$.
The desired count is the $N$th Fourier coefficient of $S W$.
Unique factorization gives
$\int_0^1|W|^2=|\mathcal M_1||\mathcal I_R|\ll X/L^2$.
Take the disjoint arcs about reduced $c/q$ with $q\le Q$ and common
radius $2Q/X$ on the circle. Outside them we can choose
$Q<q\le X/Q$ and $|\alpha-c/q|\le q^{-2}$.
Lemma~\ref{lem:inputs}, subtraction of prime powers and partial
summation over $(0.4X,0.6X]$ give
\[
 \sup_{\text{minor arcs}}|S|\ll XL^5(Q^{-1/2}+X^{-1/5}).
\]
Bessel's inequality bounds the sum of squares of the minor-arc
coefficients by $O_B(X^3L^8/Q)$. Their absolute values exceed $X/L^4$
at most $O_B(XL^{16-B})$ times.

For $\alpha=c/q+\beta$ on a major arc define
\[
 S_0(\beta)=\int_{0.4X}^{0.6X}\frac{e(y\beta)}{\log y}\,dy,\qquad
 W_0(\beta)=\sum_{m\in\mathcal M_1}\int_R^{1.01R}
                         \frac{e(mz\beta)}{\log z}\,dz .
\]
For every fixed $D>0$ we have
\begin{align*}
 S(\alpha)&=\frac{\mu(q)}{\varphi(q)}S_0(\beta)+O_{B,D}(XL^{-D}),\\
 W(\alpha)&=\frac{\mu(q)}{\varphi(q)}W_0(\beta)+O_{B,D}(XL^{-D}).
\end{align*}
Apply Lemma~\ref{lem:inputs} in reduced classes to $p$ and, for each
fixed $m$, to $r$. Every $m$ is a unit modulo $q$, so the rational
phase sum over reduced classes equals $\mu(q)$ in both cases.
Taking initial precision $D+2B+5$ absorbs the number of classes and
the phase variation $O(Q)$. Here the sum over $m$ is left discrete.
The total arc length is $O(Q^3/X)$, so with $D>3B+6$ the substitution
costs $O_B(X/L^5)$ in the Fourier coefficient.

Write $c_q(N)=\sum_{c\bmod q,\,(c,q)=1}e(cN/q)$ and
\[
 C_Q(N)=\sum_{q\le Q}\frac{\mu(q)^2c_q(N)}{\varphi(q)^2}.
\]
Summing the rational phases first leaves the same $\beta$ integral
for every denominator. Partial integration and
$\sum_{m\in\mathcal M_1}m^{-1}\asymp L^{-1}$ give
\[
 |S_0(\beta)|\ll\frac{X}{L(1+X|\beta|)},\qquad
 |W_0(\beta)|\ll\frac{X}{L^2(1+X|\beta|)} .
\]
Extending to all real $\beta$ therefore costs
$O(|C_Q(N)|X/(QL^3))$. Fourier inversion for the convolution gives
\begin{equation}\label{eq:major}
 C_Q(N)\sum_{m\in\mathcal M_1}\int_R^{1.01R}
       \frac{dz}{\log z\,\log(N-mz)} .
\end{equation}
The indicator of the long prime window equals one throughout, by
the strict buffers from Section~2. The sum of integrals is
$\asymp X/L^3$.

For even $N$ the complete series equals $\sigma(N)$. Its Euler
factor at $\ell$ is $1+c_\ell(N)/(\ell-1)^2$, where $c_\ell(N)$ is
$\ell-1$ if $\ell\mid N$ and $-1$ otherwise. For squarefree $q$ we
have $|c_q(N)|\le(q,N)$. Consequently the absolute tail is bounded by
$Y_N=\sum_{q>Q}\mu(q)^2(q,N)/\varphi(q)^2$, and
\[
 \sum_{N\le 2X}Y_N
 \le 2X\sum_{q>Q}\frac{\tau(q)}{\varphi(q)^2}
 \ll XQ^{-1/2}.
\]
Here $(q,N)=\sum_{d\mid(q,N)}\varphi(d)$ and
$\sum_q q^{1/2}\tau(q)/\varphi(q)^2<\infty$, by the usual
$q^{o(1)}$ bounds for $\tau(q)$ and $q/\varphi(q)$.
Writing $\sigma_* = 2\prod_{\ell>2}(1-(\ell-1)^{-2})>0$,
we have $Y_N\le\sigma_*/2$ except at $O(XQ^{-1/2})$ centres.
For all remaining even $N$ we have $C_Q(N)\asymp\sigma(N)$.
Substituting in \eqref{eq:major} and subtracting the two arc errors
proves the lemma.
\end{proof}

\section{Selecting the pairs}

Set $h_r=\min(A_1(N,r),A_2(N,r))$ in the boxes and $K=\sum_r h_r$.
With $C\ge 1$ an upper bound for all the cell ratios,
\[
 h_r\ge \frac{A_1(N,r)-|\Delta_{Nr}|}{C}.
\]
Indeed $A_1\le|\Delta_{Nr}|+C A_2$, while the proposed lower bound
is also at most $A_1$. Choose, for example, $F=A+12$ and $B=2A+40$.
The union over $O(L)$ boxes of all exceptions in \eqref{eq:rot} and
Lemma~\ref{lem:supply} has size
\[
 O_{a,b,A}\bigl(X(L^{9-F}+L^{17-B}+L^{1-B/2})\bigr)
 \ll_{a,b,A} XL^{-A}.
\]
On the complement, each box supplies $\gg\sigma(N)X/L^3$ pairs.
It follows that $K\gg_{a,b}\sigma(N)X/L^2$ for the same $N$.

\begin{lemma}[Capping the selected mass]\label{lem:cap}
One can choose integers $0\le k_r\le h_r$ with
\[
 T=\sum_r k_r\asymp_{a,b}\sigma(N)X/L^2,\qquad
 k_{\max}=\max_r k_r\le X^{0.29}.
\]
\end{lemma}
\begin{proof}
Let $H_N=\sigma(N)X/L^2$ and choose the target
$T=\min(K,\lfloor H_N\rfloor)$. Since $H_N\ge\sigma_*X/L^2$,
$\lfloor H_N\rfloor\ge H_N/2$ for all sufficiently large $X$,
uniformly in $N$. The lower bound for $K$ and $T\le H_N$ give
both estimates for $T$. In any fixed ordering of the columns take
as many pairs as possible up to $h_r$ and the unfilled target.
All counts are integers and $K\ge T$, so this ends at exactly $T$.
Each column has at most $M\le X^{0.29}$ available labels $m$.
\end{proof}

This selection is a simplification in the present draft. The source
argument \cite{Typical,Existence} bounds all available pairs from above
by a two-dimensional upper sieve. We need only an upper bound on
the selected mass. The cap is imposed before choosing any signs.

\section{A large fibre and simultaneous exact equalities}

At each used $r$, select $k_r$ rows of each shape independently of
the other columns. In the integer matrix $U$ with row labels $m$
and column labels $r$, put $-1$ on the chosen first shape, $+1$ on
the chosen second shape, and zero elsewhere. Every column sums to
zero. Each selected pair $(m,r)$ names a unique genuine row $rm$.

\begin{lemma}\label{lem:fibre}
There exists $z\in\{-1,0,1\}^{\{r:k_r>0\}}$ such that
$Uz=0$ and $\sum_r k_r|z_r|\ge T/4$.
\end{lemma}
\begin{proof}
Map a uniform sign vector $\varepsilon$ to $U\varepsilon$. There are
at most $\lceil X^{0.29}\rceil$ row labels, and the absolute value of
each integer coordinate is at most $\lceil X\rceil$. The largest
fibre therefore has probability at least $\exp(-O(X^{0.29}L))$.
Fix $\varepsilon^0$ in this fibre. The distance
$Z=\sum_r k_r\mathbf 1_{\varepsilon_r\ne\varepsilon_r^0}$
has mean $T/2$ under the unrestricted uniform distribution. The
bounded-sum inequality of Hoeffding \cite{Hoeffding} gives
\[
 \Pr(Z<T/4)\le
 \exp\left(-\frac{T^2}{8\sum_r k_r^2}\right)
 \le\exp\left(-\frac{T}{8k_{\max}}\right)
 \le\exp(-c_{a,b}X^{0.71}/L^2).
\]
This is smaller than the fibre probability. Hence some
$\varepsilon^1$ in the fibre has $Z\ge T/4$, and
$z=(\varepsilon^1-\varepsilon^0)/2$ works.
\end{proof}

Put $\delta(rm)=z_r U_{mr}$ on the selected rows and zero elsewhere.
Both $w_\pm=\mathbf 1\pm\delta$ take values in $\{0,1,2\}$.
For each $r$ the sum of changes is zero by the column sum of $U$.
For each exact cofactor $m$ the same holds by $Uz=0$. Every changed
row has
\[
 ru> X^{0.71+0.075}>(1.1X)^{3/4}\ge N^{3/4},
 \qquad rv>ru .
\]
A divisor $d\le N^{3/4}$ of such a row which involves $r$ can only be
$r$ itself. In that case sum the column identity. For the remaining
divisors sum the cofactor identities over all $m$ divisible by $d$.
The case $d=1$ is included. This proves \eqref{eq:exact} for both signs.

\section{Signed cancellation and quadratic separation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sep}]
Use $w_+$ and abbreviate $D_r=D_r(w_+)$. Put $t=\log r/L$ and
$s=\log u/L$. Since $\log(rm)=L+O(1)$,
\[
 f(r,m)/L=t s(1-t-s)+O(L^{-1}).
\]
At fixed $r$ the derivative of $s(1-t-s)$ is at least $0.029$ between
the two ranges for large $X$. Their separation is at least $0.04$.
Thus every chosen second-shape price exceeds every chosen first-shape
price in that column by at least $cL$. Lemmas~\ref{lem:cap}
and~\ref{lem:fibre} yield
\[
 \sum_r |D_r|\gg\frac{L}{\sigma(N)P_N}\sum_r k_r|z_r|
 \gg_{a,b}1 .
\]
The prime reciprocal sum over $N^a<r<N^b$ is $O_{a,b}(1)$.
Cauchy--Schwarz applied to $\sqrt r\,|D_r|$ and $1/\sqrt r$ now
gives the lower bound for $\sum_r rD_r^2$.

For the signed sum use a different uniform expansion,
\[
 f(r,m)=\frac{(L-\log m)\log u\,\log v}{L^2}+O(1).
\]
Indeed $\log r=L-\log m+O(1)$ and
$(\log(rm))^{-2}=L^{-2}+O(L^{-3})$. The leading term depends only
on $m$ because its ordered factorization is unique. The equations
$Uz=0$ cancel it exactly. At most $2T$ rows contribute to the
remainder, giving
\[
 \left|\sum_r D_r\right|\ll\frac{T}{\sigma(N)P_N}\ll L^{-1}.
\]
Changing to $w_-$ negates every $D_r$ and preserves all bounds.
The finite block cover from Section~2 completes the proof.
\end{proof}

\begin{corollary}[Energy of the table]\label{cor:plus}
For the fixed columns and normalization above, put
$\mathcal E(w)=\sum_r r F_r(w)^2$. At least one of the two tables
$w_\pm$ satisfies $\mathcal E(w_\pm)\ge\mathcal E(\mathbf 1)+c_{a,b}$
for some $c_{a,b}>0$.
\end{corollary}
\begin{proof}
The displacements are opposite, so expanding both squares gives
\[
 \frac{\mathcal E(w_+)+\mathcal E(w_-)}{2}
   =\mathcal E(\mathbf 1)+\sum_r rD_r(w_+)^2 .
\]
Apply \eqref{eq:energy} to the average and choose the larger term.
\end{proof}

\section{Limitations and open problems}
Corollary~\ref{cor:plus} compares reweighted tables and implies no
threshold violation for the unweighted reflected-prime table. The
construction perturbs only products of three distinct primes and
does not exchange prime and semiprime cofactors. The exponent $3/4$
is an achievable observation depth rather than a proved recovery
threshold; the prescribed exponent interval in $(0.71,0.72)$ is
fixed before $X$ grows, and both the implied constants and the
exceptional set may depend on it and on the desired saving $A$.
Determining the maximal divisor depth at which exact
divisor-preserving $\{0,1,2\}$-perturbations can separate the
weighted column energy remains open.

\section*{Formal verification}
\begingroup\sloppy
The main theorem and supporting estimates of this article have been
formalized in Lean~4.36.0 (commit
\texttt{611c117bfaf7}, Mathlib
\texttt{fc4f59e577fe}) across 33~project
modules (\texttt{5{,}430} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries
\nolinkurl{Nine.S10037Main.column_energy} (\nolinkurl{Nine/S10037Main.lean}),
\nolinkurl{Nine.S10037Meaning.price_pairs},
\nolinkurl{Nine.S10037Meaning.support}, and
\nolinkurl{Nine.S10037Arc.supply} have been independently replayed with
\nolinkurl{LeanChecker.replayFromImports} and depend only on the standard
axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. In the Lean development, the analytic supply
modules transitively import the bundled analytic number theory library
(\nolinkurl{vendor/src/MathlibNt}) and the bundled Lean~4.36.0 Dirichlet
GRH progression formalization (\nolinkurl{vendor/grh/src}, credited in
\nolinkurl{vendor/README.md}); no extra axioms are introduced. Kernel
checking certifies the formalized proof terms relative to the stated
Lean definitions and bundled libraries, and does not replace
independent mathematical peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. The exact divisor-count conservation and
column-energy separation grew out of two consecutive platform
submissions: an initial two-shape cofactor exchange on reflected
three-prime rows and its extension to typical even centers via
fine-cell rotated frequency comparison, a prime-convolution main arc,
and a large sign-vector fibre, alongside a methodological
comparison record for general unit-row exchanges. OpenAI Codex helped
us draft and revise the manuscript, work out the capped pair-selection
step in Section~5 and the averaged energy comparison in
Corollary~\ref{cor:plus}, and prepare the verification materials. The companion Lean~4.36.0 formalization builds on Mathlib and on bundled upstream analytic number theory and Dirichlet GRH formalizations credited in \texttt{lean/vendor/README.md}.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape
$^{1}$School of Physics, Zhejiang University\qquad
$^{2}$Independent Researcher\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Jihang Chen$^{1}$ &
\href{mailto:3230100966@zju.edu.cn}{\nolinkurl{3230100966@zju.edu.cn}} &
\href{https://orcid.org/0009-0004-5032-3075}{\nolinkurl{https://orcid.org/0009-0004-5032-3075}}\\
Changlong Du$^{2}$ &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Yu Peng$^{2}$ &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}

\end{document}